\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath,microtype}
\definecolor{ink}{HTML}{155664}
\definecolor{lightink}{HTML}{48666F}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Meng (contributor)},pdftitle={The spread of the Johnson graph and its extremizers}}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{1.6ex plus 0.4ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.3ex plus 0.4ex}{.6ex}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\DeclareMathOperator{\Var}{Var}

\begin{document}
\noindent{\small\color{lightink} PROBABILITY \quad / \quad PREPRINT \hfill 15 December 2026}\par
\vspace{.6em}
{\noindent\LARGE\bfseries The spread of the Johnson graph and its extremizers\par}
\smallskip
\noindent{\large Wentao Meng}\quad{\small Contributor \quad\href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}\par
\noindent{\color{ink}\rule{\linewidth}{.65pt}}\par
\noindent\textbf{Abstract.} We determine the maximum variance of a function on the uniform slice of the Boolean cube that changes by at most one under a single exchange. On the Johnson graph $J(N,n)$ this spread equals $n(N-n)\lfloor N^2/4\rfloor/[N^2(N-1)]$. Every extremizer counts the selected elements of a fixed set of size as close as possible to $N/2$, up to an additive constant. We give a quantitative approximation in distribution by hypergeometric laws and deduce a central limit theorem for near extremizers. The proof sorts the function without changing its law and uses the first two nonconstant spectral levels of the exchange operator.

\smallskip
\noindent{\small\color{lightink}\textbf{Provenance.} This work was produced primarily with OpenAI Codex, which developed the argument, wrote the checks and prepared the manuscript. The contributor directed the work and has checked and understood parts of it. No independent external review or formal verification is claimed.}\par

\section{Spread on a slice}
Let $S$ be uniform on the $n$-subsets of $[N]=\{1,\dots,N\}$, $1\le n<N$, and put $m=N-n$. Join two vertices if they differ by one exchange. This gives the Johnson graph $J(N,n)$. Write $S-i+j$ for the result of removing $i\in S$ and adding $j\notin S$. We study real functions satisfying
\begin{equation}\label{lip}
  |f(S)-f(S-i+j)|\le1 .
\end{equation}
Examples include counts of individuals with a specified attribute, and the number of distinct categories in the sample. The largest variance under \eqref{lip} is the spread of the graph in the sense of Alon, Boppana and Spencer \cite{abs}. For the related question of controlling all exponential moments see Bobkov, Houdr\'e and Tetali \cite{bht}. Our argument concerns the variance and its equality cases.

\begin{theorem}\label{max}
Every function satisfying \eqref{lip} obeys
\[
 \Var f(S)\le\frac{nm}{N^2(N-1)}\left\lfloor\frac{N^2}{4}\right\rfloor .
\]
Equality holds precisely for $f(S)=b+|S\cap A|$ with $b$ constant and $|A|\in\{\lfloor N/2\rfloor,\lceil N/2\rceil\}$. Complementing $A$ absorbs a change of sign.
\end{theorem}

\begin{theorem}\label{stability}
Set $c=nm/[N(N-1)]$ and $\delta=cN/4-\Var f(S)$. For some integer $0\le D\le N$ there is a coupling of $X$ with the law of $f(S)$ and a hypergeometric variable $K$ counting the marked individuals in an $n$-sample from a population of size $N$ with $D$ marks, such that
\[
 \E[(X-\E X)-(K-\E K)]^2\le3\delta,\qquad
 \frac cN(D-N/2)^2\le3\delta .
\]
\end{theorem}
The coupling can rearrange the values of the function on the slice. For even $N$ the deficit $\delta$ is exactly the difference from the spread. For odd $N$ it includes the rounding term $c/(4N)$.

\section{Sorting while preserving the law}
Fix $i<j$. For each $(n-1)$-subset $T$ disjoint from $i,j$, put the larger of $f(T+i), f(T+j)$ on $T+i$, and the smaller on $T+j$. Do not change other values. The multiset of function values is preserved.

To see that \eqref{lip} survives, first consider two adjacent sets both containing $i$ but not $j$. Their partners under the transposition are adjacent as well. Two coordinatewise changes of size at most one change a maximum by at most one. The minimum case is identical. If adjacent sets contain opposite singletons from $\{i,j\}$, they are partners. If one endpoint contains both labels or neither, it is adjacent to both members of the partner pair at the other end, whenever that end moves.

At each step choose a pair that changes the assignment. The sum $\sum_S f(S)\sum_{i\in S}i$ strictly decreases and only finitely many assignments are possible. We obtain a function $g$ with the law of $f$ satisfying
\begin{equation}\label{sort}
 0\le g(T+i)-g(T+j)\le1,\qquad i<j.
\end{equation}
All differences associated with a fixed pair now have a common sign.

\section{An estimate from two spectral levels}
Use the uniform inner product. Define
\[
 (\mathcal L h)(S)=\sum_{i\in S,\,j\notin S}\{h(S)-h(S-i+j)\}.
\]
Reversing each oriented edge shows that $\mathcal L$ is self-adjoint and
\begin{equation}\label{dir}
 \langle h,\mathcal L h\rangle
 =\tfrac12\E\sum_{i\in S,\,j\notin S}\{h(S)-h(S-i+j)\}^2 .
\end{equation}
We give the needed spectral calculation for completeness. For a $k$-set $B$ put $h_B(S)=\ind_{\{B\subseteq S\}}$ and let $U_k$ be the span of these indicators. Summing over one-element extensions of a $(k-1)$-set gives $n-k+1$ times its indicator. Thus $U_0\subseteq U_1\subseteq\cdots\subseteq U_n$, with $U_n$ the full space. By counting according to whether $S$ misses zero, one, or more elements of $B$,
\[
 \mathcal Lh_B=k(N-k+1)h_B-(n-k+1)\sum_{i\in B}h_{B-\{i\}} .
\]
Consequently $U_k$ is invariant, and self-adjointness shows that on $U_k\cap U_{k-1}^{\perp}$ the eigenvalue is $k(N-k+1)$. It is $N$ at $k=1$ and at least $2(N-1)$ for $2\le k\le n\le N-1$.

Write $g-\E g=G+R$, where $G(S)=\sum_{i\in S}a_i$ is the projection onto $U_1$, $\sum_i a_i=0$, and $R\perp U_1$. It follows that
\begin{equation}\label{spec}
 2(N-1)\Var g\le\langle g,\mathcal Lg\rangle+(N-2)\Var G .
\end{equation}
For $T$ uniform among $(n-1)$-sets avoiding $i,j$,
$\E_T[g(T+i)-g(T+j)]=a_i-a_j$.
Indeed, multiplying the left side by $c=\Pp(i\in S,j\notin S)$ gives the inner product with the difference of the two membership indicators. Projection preserves this inner product. Thus $0\le a_i-a_j\le1$ for $i<j$. Group the terms of \eqref{dir} by pairs, using $z^2\le z$ on $[0,1]$ and \eqref{sort}. For $G$, use its eigenvalue $N$. This gives
\[
 \langle g,\mathcal Lg\rangle\le c\sum_{i<j}|a_i-a_j|,\qquad
 \Var G=c\sum_i a_i^2=\frac cN\sum_{i<j}(a_i-a_j)^2 .
\]
Substitution in \eqref{spec} yields
\begin{equation}\label{cube}
 2(N-1)\Var g\le
 c\sum_{i<j}\left\{|a_i-a_j|+\frac{N-2}{N}(a_i-a_j)^2\right\}.
\end{equation}

\section{Extremizers and stability}
\begin{proof}[Proof of Theorem~\ref{max}]
Let $u_i=a_i-\min_j a_j$. The differences are unchanged and $u_i\in[0,1]$. The right side of \eqref{cube} is convex in each coordinate. Moving coordinates individually to endpoints can only increase its maximum. With $D$ ones, the right side is $2c(N-1)D(N-D)/N$. Maximizing over $D$ gives the bound, attained by $|S\cap A|$ with coefficients $\ind_{\{i\in A\}}-|A|/N$ in the formula for $\Var G$. For $N=2$ the two values must differ by one for equality, proving that case.

For $N>2$ the coordinatewise convexity is strict. Hence at equality every $u_i$ is an endpoint and the number of ones is as close as possible to $N/2$. Each difference in \eqref{sort} has mean zero or one, so it is identically equal to $a_i-a_j$. Connectivity gives the stated form for $g$.

It remains to undo the sorting. Suppose a nontrivial sort on $i,j$ produced $b+|S\cap A|$. Necessarily $i\in A,j\notin A$. Before sorting, the pair at $T$ took values $b+|T\cap A|$ and one more, in some order. If $T,T'$ differ by an exchange across $A,A^c$, their base counts differ by one. Opposite orders would give a difference of two between adjacent sets after adjoining the same $i$ or the same $j$.

For $n=1$ or $N-1$ there is only one $T$. Otherwise both remaining classes are nonempty. Cross-class transpositions generate all permutations of the remaining labels, since a same-class transposition is a product of three cross-class transpositions through an opposite label. On subsets omit any step leaving the subset unchanged. All pairs must therefore have the same order. Undoing the sort can only interchange the labels $i,j$ in $A$. Iterate backwards to obtain the claim for $f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{stability}]
Put $B=\sum_i u_i$, $H=\sum_i u_i(1-u_i)$. Pairwise comparison by $|x-y|\le x(1-y)+y(1-x)$ and expansion yield
\[
 \sum_{i<j}|u_i-u_j|\le B(N-B)-H,\quad
 \sum_{i<j}(u_i-u_j)^2=B(N-B)-NH .
\]
Consequently
$\Var g\le c\{B(N-B)/N-H/2\}$ and
$\Var G=c\{B(N-B)/N-H\}$.
Thus $\E R^2\le cH/2$ and $\delta\ge c\{(B-N/2)^2/N+H/2\}$.
Set $e_i=\ind_{\{u_i\ge1/2\}}$, $D=\sum_i e_i$, $K=\sum_{i\in S}e_i$. Since $\sum_i(u_i-e_i)^2\le H$, centering the coefficients and applying the linear variance identity gives $\E[G-(K-\E K)]^2\le cH$. By orthogonality,
$\E[(g-\E g)-(K-\E K)]^2\le3cH/2\le3\delta$.
Finally $|D-B|\le\sqrt{NH}$, so $(x+y)^2\le3(x^2+y^2/2)$ gives the second assertion. Take $X=g(S)$.
\end{proof}

\section{A limiting consequence}
If $\min(n,m)\to\infty$ and $\Var f$ divided by the spread tends to one, then
\[
 (f(S)-\E f(S))/\sqrt{\Var f(S)}\ \Longrightarrow\ N(0,1).
\]
Indeed $\delta=o(cN)$, so Theorem~\ref{stability} gives $D/N\to1/2$ and a negligible centered coupling error on the standard deviation scale. The hypergeometric variance is asymptotic to $\Var f$ and diverges. For the usual normal approximation, insert Stirling's formula in $\binom Dj\binom{N-D}{n-j}/\binom Nn$. For $|j-nD/N|\le C\sqrt{\Var K}$ each expected cell count is at least $\min(n,m)/3$ eventually and its displacement is $O_C(\sqrt{\min(n,m)})$. The linear terms cancel. The quadratic term is $-(j-nD/N)^2/(2\Var K)$ up to $O_C(N^{-1})$, and the logarithmic remainder is $O_C(\min(n,m)^{-1/2})$. The prefactor is asymptotic to $(2\pi\Var K)^{-1/2}$. Summing on fixed central intervals and using Chebyshev's inequality outside them proves the assertion.

\paragraph{Finite checks.}
From \texttt{anc/} run \texttt{python -B johnson\_enum.py} with Python 3.10 or later. The supplied JSON records a check of 94,377 sorted integer functions with one value fixed, for $2\le N\le8$, $1\le n\le N/2$. Such checks do not enter the proof. Integer values suffice at the vertices of the anchored edge-constraint polytope: tight edges must connect all vertices, since otherwise shifting one component slightly in either direction preserves feasibility. Propagation along tight edges gives integrality.

\end{document}